%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks
\title{Random nonbases and the enumeration of representable matroids}
\author{Ruiqing Yan \qquad Ting Gan\\[4pt]
\small School of Computer Science, Wuhan University}
\hypersetup{pdftitle={Random nonbases and the enumeration of representable matroids},
 pdfauthor={Ruiqing Yan, Ting Gan},
 pdfkeywords={representable matroids, nonbases, asymptotic enumeration, random matrices}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $R_n$ count the labelled matroids on $[n]$ representable over at
least one field. Put $r=\lfloor n/2\rfloor$ and $d=(r-1)(n-r-1)$.
Nelson conjectured that almost every representable matroid has middle
rank and exactly $d-1$ nonbases, and that almost every middle-rank
matroid with exactly $d-1$ nonbases is representable.
We prove the second assertion and disprove the first. Almost every
family of $d$ distinct $r$-subsets of $[n]$ is the full set of nonbases
of a matroid representable over a number field. Counting only representable matroids
of middle rank with exactly $d$ nonbases gives a lower bound that
exceeds Nelson's predicted total by a factor asymptotic to $\binom nr/d$. Together with Nelson's upper bound this gives
$\log_2 R_n\sim n^3/4$. Whether middle rank is typical remains open.

The prescribed minors vanish transversely. The representation result
extends to $\min(r,n-r)\ge n^{2/3+\epsilon}$ for fixed $\epsilon>0$,
with $d$ defined using the chosen rank. We construct a singular solution
over a finite field, prescribe its quadratic terms to obtain a ramified
lift, and use fourth-order terms to rule out all additional vanishing
minors. Counting products of minors by their column degrees also
sharpens the upper bound at lower orders.
\end{abstract}

\section{Introduction}
How many of the matroids on $[n]=\{1,\ldots,n\}$ are representable
over at least one field? Write $R_n$ for this number, counting each
labelled matroid once, regardless of the fields over which it can be
represented. Nelson \cite{Nelson} proved that almost all matroids
are nonrepresentable and proposed an asymptotic formula for $R_n$.

A rank-$r$ matroid on $[n]$ is determined by its nonbases, the
$r$-subsets of $[n]$ that are dependent. We call an $r$-subset a
\emph{position}. In a representation by an $r$ by $n$ matrix of full
row rank, the nonbases are precisely the positions at which the
maximal minors vanish. Put
\[
 s=n-r,\quad D=rs,\quad d=D-n+1,\quad Z=\binom nr,\quad
 a_n=1+(n\bmod 2).
\]
Unless otherwise indicated $r=\lfloor n/2\rfloor$. We refer to
$\lfloor n/2\rfloor$ and $\lceil n/2\rceil$ as the middle ranks.

Nelson's Conjecture 4.1 \cite{Nelson} makes two predictions about
the family of middle-rank matroids with exactly $d-1$ nonbases.
Almost every representable matroid should belong to this family,
and almost every member of the family should be representable.
The predicted count is $R_n\sim a_n\binom Z{d-1}$.

The choice of $d-1$ has a geometric explanation. Row operations and
nonzero column scalings preserve the set of nonbases. In a basis chart
$[I_r\mid H]$, regard the nonzero entries of $H$ as the edges of a
bipartite graph on the rows and columns of $H$. If this graph is
connected, the only stabilizing scalings come from a common scalar.
In the full matrix space the orbits therefore have dimension $r^2+n-1$, leaving $d$ parameters.
Prescribing $d-1$ independent equations leaves a curve on which one
might hope to avoid the zeros of the remaining minors. At a transverse
solution of $d$ equations there is no such curve modulo the symmetries.

Our main result is that almost every choice of $d$ equations nevertheless
admits a solution with no additional vanishing minor. We call a
representation \emph{transverse} if the differentials of the vanishing
maximal minors are linearly independent there.
\begin{theorem}\label{main}
Let $S$ be a uniformly chosen $d$-element family of positions.
With probability $1-o(1)$ there is a transverse representation over
a number field whose set of nonbases is exactly $S$. On the same event
every subfamily of $S$ admits such a representation, possibly by a
different matrix.
\end{theorem}

The distinction between $d-1$ and $d$ changes the count by an
unbounded factor. The following corollary allows all ranks.
\begin{corollary}\label{count}
For $j=d-1,d$, the number of labelled matroids on $[n]$ with at most
$j$ nonbases is $(1+o(1))a_n\binom Zj$. The same asymptotic formula
holds both for representable matroids and for matroids representable
over a number field. In particular,
\[
 \frac{R_n}{a_n\binom Z{d-1}}\ge(1-o(1))\frac{Z-d+1}{d}.
\]
\end{corollary}
\begin{proof}
At rank $r$, distinct families of nonbases give distinct matroids.
Theorem~\ref{main} thus gives the lower bound for $j=d$. Deleting
a uniformly chosen member of a uniform $d$-set gives a uniform
$(d-1)$-set, so the subfamily assertion gives the other lower bound.
For odd $n$, duality gives the same counts at the other middle rank.

For the upper bound we count all possible families of nonbases.
For rank $l$ put $Z_l=\binom nl$
and $b=D-l(n-l)$. Successive binomial ratios and
$\ln(x/y)\ge 2(x-y)/(x+y)$ for $x\ge y>0$ give
$\ln(Z/Z_l)\ge2b/(n+1)$. For $Z_l\ge 4j$ the count is at most
$2\binom{Z_l}j\le 2\binom Zj\exp(-2bj/(n+1))$.
For $Z_l<4j$ use $2^{4j}$. Summing over $b>0$ is negligible.
At middle rank the lower terms of the binomial sum are negligible too.
\end{proof}
It follows that almost every middle-rank matroid with exactly $d-1$
nonbases is representable, as Nelson predicted. Yet among representable
matroids the proportion with at most $d-1$ nonbases is
$O(n^{5/2}2^{-n})$. This disproves both the proposed description of
a typical representable matroid and the formula for $R_n$.

We combine Stirling's formula for our lower bound with
Nelson's upper bound \cite[Theorem~3.1 and the subsequent discussion]{Nelson} to obtain
\[
 \tfrac14 n^3-\tfrac58 n^2\log_2 n+O(n^2)
 \le\log_2 R_n\le
 \tfrac14 n^3-\tfrac38 n^2\log_2 n+O(n^2).
\]
In particular, $\log_2 R_n\sim n^3/4$. The coefficient of
$n^2\log_2 n$ in a two-term asymptotic formula remains open.
Nor do we know whether almost all representable matroids have middle
rank, or what proportion have more than $d$ nonbases.
Theorem~\ref{upper} sharpens the upper bound at order $n^2$ and below.
Theorem~\ref{wide} extends the representation theorem to ranks with
$\min(r,n-r)\ge n^{2/3+\epsilon}$.

\subsection*{Proof outline}
We start with a matrix over $\F_p$, where $p=101$. By counting kernels,
the limiting probability that a uniform square matrix has corank one is
$c=p^{-1}\prod_{i\ge1}(1-p^{-i})/(1-p^{-1})^2>1/p$.
The strict inequality controls the contribution of pairs of matrices
with unusually many common corank-one positions in our second moment.

We choose a small space of infinitesimal deformations of the matrix,
then sample $d$ corank-one positions whose differentials annihilate
that space. Section~\ref{sampling} shows that typically these are all
the infinitesimal deformations left after quotienting by the symmetries.
At this stage many unchosen minors also vanish.

Two features of the construction allow us to remove these extra zeros.
First, many positions give the same differential up to scale.
Within each such class we can change the quadratic terms without
changing the linear equations. Section~\ref{fibres} shows that even
after prescribing the quadratic obstruction, the sampled positions
are asymptotically uniform in total variation. Second, the quadratic
system has a simple zero over an extension field in which the values
of quartic forms span the entire field. In Section~\ref{lifting} we
lift this zero and use the randomness of the fourth-order terms to
exclude all extra zeros at once. The third-order equations determine
the first correction to the chosen zero. At fourth order we test
the next correction jointly with the remaining minors, since conditioning
on the correction alone can destroy the independence we need.

Section~\ref{weights} gives the independent counting argument.
Appendix~\ref{estimates} proves the random matrix estimates used in
Section~\ref{sampling}. Appendix~\ref{range} explains how to strengthen
them when the rank is sublinear. We write $\log=\log_2$ and use
\emph{exponentially small} for $2^{-\Omega(n)}$. All asymptotics are
as $n\to\infty$. In the lifting argument constants may depend on $p$.

\input{sampling}
\input{fibres}
\input{lifting}
\input{weights}
\appendix
\input{estimates}
\input{range}
\section*{Disclosure of AI assistance}
The authors used ChatGPT, Kimi, and Step to assist
with exploratory discussions, mathematical reasoning, literature searches,
computational checks, and the drafting and review of this manuscript.

\end{document}

%% file: sampling.tex
\section{Sampling a prescribed kernel}\label{sampling}
We call the initial matrix the \emph{root} and a first-order perturbation
of it a \emph{velocity}. The aim is to prescribe the kernel of the
differentials at the sampled positions. We also need the constant term
in the lifting equations to lie outside the image of these differentials.

\paragraph{The linear and affine tests.}
For $A\in\F_p^{r\times n}$ let $T$ consist of its corank-one positions.
At $G\in T$ normalize a left null row $a$ and a right null column $x$
(extended by zeros) by their first nonzero entries. The differential
up to scale is $X_G(B)=aBx$. It vanishes on every trivial velocity
$UA+A\operatorname{diag}(v)$ arising from a row operation or a column
scaling. We write $V$ for the quotient by these velocities. For an arbitrary fixed
entrywise integral lift, put $c_G=\widehat a\widehat A\widehat x/p\bmod p$
using zero-preserving lifts of the factors. This depends only on the
differential line, as do $a,x$. With $\chi$ a nontrivial additive character
write $\psi(z)=\E_{\lambda\ne0}\chi(\lambda z)$ and
$b(v)=\E_T\psi(X_Gv)$. For the affine test we use $b_c(v)=\E_T\psi(c_G+X_Gv)$.
Since $p1_{t=0}=1+(p-1)\psi(t)$, these averages determine the
probabilities that the corresponding tests vanish.

\begin{lemma}\label{root}
There is a set of typical matrices of probability $1-o(1)$ on which
$\dim V=d$, $|T|/Z=c+O(n^{-10})$, every corank is at most $\sqrt{2n}$,
and the row code and its dual have minimum weight $\Omega(n)$.
For $\delta=n^{-.01}$,
\[
 \#\{v:|b(v)|\ge\delta\}\le p^{O(n^{1.96}\log n)},\qquad
 \sup_{v\ne0} b(v)\le1-\Omega(n^{-.006}),\qquad
 \sup_v b_c(v)\le1-\Omega(1).
\]
Fix a typical $A$ and draw $A'$ independently and uniformly.
Write $T'$ for its corank-one positions, $J=T\cap T'$ and $z=|J|/Z$.
For every such $A$ we have
\begin{align*}
 \Pr_{A'}(A'\text{ is typical},\ z>c^2+3n^{-4})
 &\le \exp(-\Omega(n^{1.997})),\\
 \Pr_{A'}(A'\text{ is typical},\ z>c^2+3\delta)
 &\le p^{-D+O(n^{1.96}\log n)}.
\end{align*}
One can mark exceptional pairs and exceptional velocities in each
typical matrix, each of relative size $\le\exp(-\Omega(n^{1.46}))$
(for pairs with first matrix fixed). Outside these exceptions, if
$z\ge c^2/2$ and $(v,v')\ne(0,0)$, then
\[
 |\E_J\psi(X_Gv)\psi(X'_Gv')|=o(\delta).
\]
The zero velocity is never marked exceptional.
\end{lemma}
Appendix~\ref{estimates} proves the lemma.

\paragraph{The sampling law.}
Choose $A$ uniformly among the typical matrices. For $k=\Theta(n^{1/4})$,
choose a uniform $k$-plane $K$ in $V$ and a uniform ordered basis of $K$.
Independently lift each basis vector to a uniform matrix in its coset,
and write $B(y)=\sum_{j=0}^{k-1}B_jy_j$ for the resulting linear family.
Let $T_K=\{G\in T:X_GK=0\}$. If $T_K$ is empty, discard the trial.
Otherwise let $S=(G_1,\ldots,G_d)$, where the $G_i$ are independent
uniform draws from $T_K$. Write $X$ for
the map with rows $X_i=X_{G_i}$, and $c_S=(c_{G_i})_i$.
We call $A,B$ and the ordered differential lines the first-order data.
\begin{lemma}\label{plant}
With probability $1-o(1)$,
\[
 |T_K|/|T|=p^{-k}(1+O(2^{-\Omega(n)})),\quad
 \ker(X:V\to\F_p^d)=K,\quad c_S\notin\im X.
\]
For a constant $\zeta>0$, every nonzero relation among the rows of $X$ has support
at least $\zeta n$. For every position $F$ let $P_F$ send a velocity to
the induced map $\ker A_F\to\operatorname{coker} A_F$.
Any nonzero element of $\im P_F^*$ expressed using fewer than $\zeta n$
rows uses just one, and at most one sampled line can lie in this image.
These support assertions hold over extensions too.
\end{lemma}
\begin{proof}
For fixed weights of modulus at most one even depending on $\lambda$,
the average $b_w(v)=\E_{G\in T,\lambda\ne0}w(G,\lambda)\chi(\lambda X_Gv)$
satisfies
\[
 \Pr_v(|b_w(v)|>\tau)\le2^{-\gamma n^2},\qquad \tau=2^{-\eps n}
\]
for some $\gamma,\eps>0$. Indeed a factor $x$ or $aA$ lands in
a given subspace of dimension $\le 2\zeta n$ with exponentially small
probability. Intersect with the corresponding code and require zeros
on a uniform complement or position. Each exposed coordinate decreases
the surviving dimension with probability bounded below until it vanishes,
by minimum weight. Use a binomial tail and then condition on $T$.
In the $2l$-th absolute moment with $l=\lfloor\zeta n\rfloor$,
orthogonality requires a full-support relation of rank-one tensors.
The two factor ranks sum to at most $2l$ by the matrix product rank
inequality, so at least $l$ successive dependencies occur on one side.
A union bound gives $2^{-\Omega(n^2)}$ before Markov's inequality.

Apply this to $b,b_c$. With high probability every coset of $K$ contains
at most a fixed $C$ points exceeding $\tau$ in absolute value for either
function. Indeed for $L$ affinely independent parameters in a random
affine map from $\F_p^k$ the images are independent uniform before
conditioning on injectivity. The union bound is
$O(p^{d+kL}2^{-\gamma n^2L})$ for sufficiently large fixed $L$,
and one may take $C=2p^L$. Also $K$ contains no nonzero such point
for $b$, and no nonzero exceptional velocity of Lemma~\ref{root}.
Every coset has at most one point with $|b|\ge\delta$, and at most one
with $|b_c|\ge\theta$ for any chosen fixed small $\theta>0$.
For the latter, the functions $\chi(\lambda(c_G+X_Gv))$ have pairwise
inner products $b(v-w)$. A maximal subfamily with absolute correlations
at most $\theta^2/2$ among those correlating with $1$ above $\theta$
has size at most $2/\theta^2$ by the Gram matrix bound. Thus there
are $p^{O(n^{1.96}\log n)}$ such points by Lemma~\ref{root}.
For both sets take differences and use $\Pr(u\in K)=O(p^{k-d})$ for $u\ne0$.

Orthogonality gives $p^k|T_K|/|T|=\sum_{u\in K}b(u)=1+O(p^k\tau)$.
On restricting to $T_K$ the bias at $v$ is the sum over $v+K$
divided by this denominator, also for $b_c$. A coset with no exceptional
point above $\tau$ survives all equations with probability
$(1+o(1))p^{-d}$, contributing $O(p^{-k})$ in total.
Cosets with exceptions but no large point contribute at most
$2^{-\gamma n^2}\exp(O(C(\delta+\theta)n^2))=o(1)$ for small $\theta$.
With a large point the single-test detection probability for a nonzero
linear coset is $\Omega(n^{-.006})-O(C\delta)$, and for any affine
test it is $\Omega(1)-O(C\theta)$. The resulting exponential savings
dominate the number of large points. This proves the first assertions.

For each draw from $T_K$, the density relative to a uniform position
is $O(p^k)$.
Thus with high probability both factor lists are independent on every
subset of size at most $4\sqrt{2n}$, by the preceding dependence bound.
For larger subsets of size $j<\zeta n$ a full-support sum of rank
at most $\sqrt{2n}$ would require at least $j/3$ dependencies on one side.
The bound $2^{-\Omega(nj)}$ remains negligible after summing over all subsets.
Moreover $\supp x_i$ meets $\supp(a_j A)$ for $i\ne j$.
To see this, first take an unrestricted random root. Two uniform
positions have distance $|G_i\setminus G_j|\ge n/8$
and the first null vector has at least $n/32$ nonzeros there except
with exponentially small probability, by uniformity conditional on corank one.
Given the second submatrix of corank one, for a fixed candidate with
$l\ge n/32$ such entries the corresponding outside columns all lie in
its hyperplane and satisfy the required weighted sum with probability
at most $p^{-l-r+1}$. Summing over $p^r$ candidates still gives an exponentially small
probability. Restricting to typical roots and sampling the two positions
from $T_K$ increases this bound by at most a factor $O(p^{2k})$.
For independent factors on both sides a full-support sum has precisely
their spans as row and column spaces. Membership in $\im P_F^*$ would
require all right supports inside $F$ and all left code supports outside.
This proves uniqueness and the relation bound. Expansion in ground-field
coordinates proves the extension assertion.
\end{proof}

%% file: fibres.tex
\section{Prescribing the quadratic obstruction}\label{fibres}
The first-order data determine which linear equations we have to solve.
They leave us free to choose the position within each differential
line. We use this freedom to prescribe the part of the quadratic
term that cannot be changed by solving a linear system.

Write $N_j=\binom{k+j-1}j$. At a position $G$ of corank one choose
a partial inverse $R_G$ supported on $G$, taking a complement of the
image to zero. Define the quadratic form $q_G=aB(y)R_GB(y)x$.
This is independent of the choice on the differential kernel.
A fibre consists of all positions with the same differential line.
The common fibre for two matrices fixes both lines.

\paragraph{Geometry of a fibre.}
For one or two independent matrices, fix a uniform $G$ conditioned to
have corank one on each side. Let $C$ be the union of the right supports,
and $D'$ the union of the supports of $aA$ on the respective sides.
With $l=1,2$ matrices, $u=r-|C|$ and $v=s-|D'|$ lie between
$.4n/p^l$ and $.6n/p^l$ except with exponentially small probability,
by uniform null lines and independent outside columns.
The fibre consists of $C$ and a common basis of size $u$ among the
$u+v$ free labels in the quotients $\ker a/\langle A_C\rangle$.
Indeed $C$ carries exactly one relation on each side.
Given the inside columns and outside hyperplane memberships, the
quotient matrices are independent $[I_u\mid H]$ with uniform $H$.
Equivalently take independent uniform matrices conditioned on a
specified basis, an event of probability bounded below.
With exponentially small exception there are at least $2^{.7n/p^l}$
common bases. To see this, two independent uniform $u$-sets differ in
$\Omega(n)$ labels except with exponentially small probability.
Their common columns are independent on each side with the same
accuracy, and conditional completion probabilities are products of
full-rank probabilities differing exponentially little from their
positive limits. Apply the variance bound and Stirling's formula.
In particular a ball of distance $\Delta_l=.01n/p^l$ around any basis
has exponentially small relative size by the binomial bound.

For two members at distance $j$ the difference of partial inverses
on $\ker a$, modulo $x$, has rank $j$. Its kernel is the span of the
common columns, of dimension $r-j-1$. More generally signed sums with
coefficients summing to zero have the rank of the corresponding sum of
zero-extended basis inverses in the quotient. Indeed their images are
relations, uniquely determined modulo $x$ by the free coordinates,
and the difference factors through the quotient.

\paragraph{A comparison for a marked position.}
Restrict to kernels with the size estimate of Lemma~\ref{plant}.
For a marked position the sampling density relative to the uniform law on $T$ is
at most $O(p^k)$ times the indicator that its line annihilates $K$. For a fixed nonzero
line the latter has probability $(p^{d-k}-1)/(p^d-1)$.
Given this, the $B_j$ are independent uniform matrices in its kernel
conditioned on independence modulo trivial velocities, an event of
probability $1-o(1)$. This comparison applies to nonnegative integrals
after forgetting the other lines. More precisely, on the size
truncation the sampling factor is at most $(1+o(1))p^k$, offset
by the hyperplane probability above. After bounding this density we
may drop the remaining truncations in upper bounds. Removing the
independence conditioning costs another factor $1+o(1)$. Exact
probabilities in the marked comparison below refer to independent
uniform kernel representatives before this conditioning. For two independent roots, whenever
the common planted set has density $\Omega(p^{-2k})$, use $O(p^{2k})$
and the two kernel tests. In particular all preceding fibre exceptions
remain exponentially small on marked samples.

In each such fibre the joint quadratic outputs have exponentially small
bias at every nontrivial frequency with exponentially small exception.
Indeed on a side with nonzero frequency write its symmetric coefficient
matrix as $D_2\ne0$ (the characteristic is odd).
For a pair of members at distance $j$, average the difference phase
over independent kernel representatives. The rows $aB_i$ and columns
$B_ix$ are independent uniform subject to annihilating $x$ and $a$,
respectively, as seen in bases putting both factors first.
Bilinear orthogonality gives $p^{-j\rk D_2}$, with the other side
bounded by one. Average over pairs, using the ball estimate, then
condition the nonnegative squared bias on independence. Markov and
a union bound over $p^{2N_2}=2^{o(n)}$ frequencies suffice.

\paragraph{The change of measure.}
By Lemma~\ref{plant}, the image of $X$ has codimension $k$ and does
not contain $c_S$. We can therefore choose coordinates on the cokernel
in which $c_S$ maps to the first unit vector. The following lemma
compares two distributions on positions, before and after prescribing
the quadratic term in these coordinates.

\begin{lemma}\label{transfer}
Choose $\Lambda$ of row rank $k$ with $\Lambda X=0$ and
$\Lambda c_S=e_0$, the first unit vector, from the first-order data.
For any fixed tuple $Q$ of $k$ quadrics, restrict to
\[
                \Lambda(q_{G_i})_i=Q
\]
and multiply the measure by $p^{kN_2}$. With the truncations below
its mass is $1+o(1)$ and its position marginal has total variation
distance $o(1)$ from the uniform law on ordered $d$-tuples of positions
after normalization. Its first-order marginal is also within $o(1)$
of the initial law in total variation.
\end{lemma}
\begin{proof}
Restrict to the event of Lemma~\ref{plant}. Require in addition
that every nonzero velocity in $K$ is nonexceptional and that each
single fibre satisfies the preceding bias bound. These restrictions concern only
first-order data. Given them the positions are independent uniform
in their fibres before the quadratic prescription. Each nonzero
frequency of the prescription acts on at least $\zeta n$ positions
by taking one nonzero coefficient relation. Fourier inversion gives
relative error $p^{kN_2}2^{-\Omega(n^2)}$ from uniform.
This proves the mass and first-order claims. It also shows that
each single member has exponentially small relative error from its
original marginal, since revealing it loses just one factor.

It remains to compare the position marginal with uniform sampling
from all positions. For fixed $A$, let $L_A(S)$ denote the density
of the truncated weighted measure relative to uniform sampling from
$T^d$, averaged over $K$ and $B$. For fixed $A,S$
there is at most one admissible $K$, so
\[
 L_A(S)\le(1+o(1))p^{kd+kN_2}/\genfrac{[}{]}{0pt}{}{d}{k}_p
 \le(1+o(1))p^{k^2+kN_2}.
\]
Write $\alpha=|T|/Z$. For two independent roots, a sample contributes
to both densities only when all its positions belong to $J=T\cap T'$.
Thus the second moment of the position density is
\[
 \E_{A,A'}(z/(\alpha\alpha'))^d\,\E_{S\in J^d}L_A(S)L_{A'}(S).
\]
An empty intersection contributes zero. Below $c^2/2$ the power is
exponentially small in $d$. Above $c^2+3n^{-4}$ use Lemma~\ref{root}:
up to $c^2+3\delta$ the overlap factor is bounded by $\exp(O(n^{1.99}))$, and above that
it is at most $(1+o(1))c^{-d}$ since $z\le\min(\alpha,\alpha')$.
In both ranges the contribution tends to zero even after multiplication
by the two density bounds. In the upper range this uses $pc>1$.
In the remaining range the power is at most $1+o(1)$ and exceptional
root pairs can be dropped at negligible cost.

Call a nonzero pair of velocities bad if its mixed bias on $J$
exceeds $2^{-\eps' n}$ in modulus. Fixing the second velocity and
using the weighted moment in Lemma~\ref{plant} with the second
test times $1_{T'}$ as weight bounds their number by
$p^{2d}2^{-\Omega(n^2)}$ for small $\eps'$. With one side zero the
bound is $p^d2^{-\Omega(n^2)}$. For allowed velocities with $l$
nonzero sides the chance both survive $d$ samples from $J$ is
$p^{-ld}\exp(o(n^2))$, by expanding $p1_{t=0}=1+(p-1)\psi(t)$
and using the mixed estimate, including its one-sided versions.
A union bound gives probability $2^{-\Omega(n^2)}$ that any allowed
bad pair survives. This bound holds before reweighting and remains
negligible after multiplication by the two density bounds.

Expand the remaining integral over kernels and bases.
Every velocity in a contributing kernel survives all sampled equations,
and the truncation excludes exceptional nonzero velocities. Thus no
contributing kernel pair contains a bad velocity pair. We retain this
restriction when dropping the exact-kernel indicators below. In the absence
of bad pairs in $K\times K'$, orthogonality gives
\[
 |T_K\cap T'_{K'}|/|J|=p^{-2k}(1+O(p^{2k}2^{-\eps'n})).
\]
Hence the $d$th power of the normalized overlap is at most $1+o(1)$
even after dropping the exact-kernel indicators. Inside this intersection,
sample independently, then reveal both lists of lines. The common
fibre exceptions contribute exponentially little after averaging
over the roots and bases, even multiplied by $p^{2kN_2}=2^{o(n)}$.
On the remaining data keep both relation-support tests. Every
nonzero joint frequency acts on at least $\zeta n$ groups on one side,
so joint inversion cancels $p^{2kN_2}$ up to relative error
$2^{-\Omega(n^2)}$. Thus the second moment is at most $1+o(1)$.
Cauchy--Schwarz proves the claim. The support truncation excludes repeated positions for large $n$,
since equal rows give a relation of support two. Uniform independent
sampling has repetitions with probability $o(1)$, so the conclusion
passes to sampling without replacement and hence to uniform families.
\end{proof}

\paragraph{High moments within a single fibre.}
The fourth-order test in Section~\ref{lifting} involves exponentially
many frequencies. For the high-rank frequencies we need a moment
bound stronger than the pair estimate above. Fix an even integer $b$.
Except with exponentially small probability, in every ordered
$b$-tuple of members with a member at distance at least $\Delta_1$
from all others, a signed sum of the inverses with signs summing
to zero has rank at least $\Delta_1/2$ on the quotient.
To prove this take a uniform quotient matrix $M$ before conditioning
on a basis. Write $R_i$ for its extended inverses and put
$l=\lceil\sqrt n\rceil$. A sum of smaller rank kills an independent
uniform $u$ by $l$ matrix $V_0$ of full column rank with joint
probability at least $(1-o(1))p^{-l\Delta_1/2}$ over $V_0$.
For $Y_i=R_iV_0$ let $W$ be the $w$-dimensional relation space of
the concatenated columns. Since $MY_i=V_0$, every relation has block
sum zero. Its projection space on the isolated first block is full
by the signed identity. Choose $w$ information coordinates outside
that block, possible by the block sum condition.
For each label $j$ let $w_j$ be the projection dimension of $W$ onto
blocks containing $j$. Visible information coordinates contribute
$uw$ in total. Choose $l$ information coordinates whose images in
the first block are independent. Each is hidden at $\ge\Delta_1$
first-block labels and contributes an additional dimension there,
by varying hidden coordinates alone. Thus $\sum w_j\ge uw+l\Delta_1$.
For fixed $W$, row choices for the $Y_i$ number at most
$p^{ubl-\sum w_j}$. For choices with exactly these relations the
conditional probability that $M$ satisfies the equations given $V_0$ is at most $p^{-u(bl-w)}$.
The union bound after recovering the low-rank probability is
$p^{-l\Delta_1/2+O(b^2l^2+bn)}$. Conditioning on a basis and
marking a line preserve the assertion. Tuples with no isolated
member have probability at most $2^{-\Omega(bn)}$ by a spanning
forest with at least $b/2$ edges and the ball estimate; the exponential
constant is independent of fixed $b$ for sufficiently large $n$.

%% file: lifting.tex
\section{The ramified lift}\label{lifting}
We now choose the quadrics in Lemma~\ref{transfer}. The resulting
inhomogeneous system must have a simple zero $z$ over a field $E$
large enough to test all $Z$ positions. We also need the values at $z$
of quartics over $\F_p$ to span $E$. The following choice achieves
both requirements with $k=\Theta(n^{1/4})$ variables.

\paragraph{The choice of the residue field.}
Let $u$ be the smallest power of two with $t=u^4\ge10n/\log p$,
$k=4u-3$, $E=\F_{p^t}$ and $q=p^t$. For a generator $b$ of
$\F_p^\times$ take $\theta^t=b$. Its order is $100t$, and
$v_2(101^j-1)=2+v_2(j)$ by repeated squaring, so its degree is $t$.
Let $z$ have coordinates $1$ and $\theta^{i u^j}$ for $1\le i<u$,
$0\le j<4$. These are independent over $\F_p$, while quartics at
$z$ span $E$ by base-$u$ expansion.
Choose $Q$ so that $R_2=e_0-Q$ has a simple zero at $z$.
Use $1-y_0^2$ first. In the chart $y_0=1$ generate successive powers
within each group by multiplication by its first entry, equate the
$u$-th power to the next group's first entry, and the last to $b$.
Homogenize these equations to degree two. Elimination leaves
$T^t-b$, separable, and the first equation has radial derivative $-2$.
Write $J_2=DR_2(z)$.

Use Lemma~\ref{transfer} with this $Q$. Choose a right inverse $H$
of $\Lambda$ and $P$ with $PH=0$ and $\binom P\Lambda$ invertible.
Lift the stacked matrix over $\mathbb Z_p$ and use the last columns
of its inverse to lift $H$. Take a matrix subspace $L$ of dimension
$d-k$ on which $PX$ is invertible and lift a basis.
Work over the unramified integer ring with residue field $E$, adjoining
$\pi$ with $\pi^2=p$. All coefficient lifts below are unramified.

\subsection{The equations through order four}
The relation $\pi^2=p$ puts the constant term of each equation at
the same order as the quadratic term in the initial deformation.
We first solve the equations at orders two and three after projecting onto
$\im X$ along $\im H$. The remaining equations will determine the
parameters of the lift.
At $\widehat A+U$ use for each specified minor the scalar Schur
complement $f_i(U)$ in bases lifting the normalized kernel and cokernel
coordinates, with remaining block invertible. Its degree-$j$ term is
$F_{j,i}$. Thus $F_0/p\bmod p=c_S$, $F_1\bmod p=X$ and
$F_{2,i}(U)\bmod p=-a_iUR_{G_i}Ux_i$ by block inversion.
For the constant, the off-diagonal blocks in the lifted bases vanish
modulo $p$, so their product vanishes modulo $p^2$.
Use
\[
 U=\pi B(y)+\pi^2Y_2(y)+\pi^3Y_3(y)+\pi^4W,\qquad W\in L,
\]
where $Y_2=Y_{20}+Y_{22}$ and $Y_3=Y_{31}+Y_{33}$, the second
index denoting homogeneous degree. Solve coefficientwise over $\F_p$
\[
 c_S+XY_2-(q_{G_i})_i=HR_2.
\]
Fix the constant solution from first-order data and take a uniform
quadratic solution. With brackets denoting the indicated mixed
terms including multiplicities, put modulo $p$
\[
 g_3=F_1(B)/p+F_2[B,Y_2]+F_3(B)=\ell+T_3,\qquad R_3=\Lambda g_3,
 \qquad XY_3+g_3=HR_3.
\]
Here $\ell$ is linear and $T_3$ cubic. Choose the linear solution
deterministically from $\ell$ and first-order data, the cubic
solution uniformly. In particular $\ell$ does not use $Y_{22}$.
Then coefficientwise
\[
 f(U)=\pi^2 H\widehat R_2+\pi^3 H\widehat R_3+
 \pi^4(\widehat XW+g_4)+O(\pi^5)
\]
where, using lifted inputs on the right and reducing at the end,
\[
 g_4=\frac{F_0/p+F_1(Y_2)+F_2(B)-H\widehat R_2}{p}
 +F_2[B,Y_3]+F_2(Y_2)+F_3[B,B,Y_2]+F_4(B).
\]
The fraction is integral by the second-order identity. For testing
other members of a fibre set the fraction to zero if that identity
fails. The third-order carry only enters at order five. In particular
the dependence of $g_{4,i}$ on $Y_{33}$ is exactly
\begin{equation}\label{polar}
 -a_iB R_{G_i}Y_{33}x_i-a_iY_{33}R_{G_i}Bx_i.
\end{equation}

\subsection{Conditional distributions}
For each $i$, the \emph{member} of the $i$th fibre is the position
$G_i$ that was drawn from it. We reveal the coefficients of the
equations in stages, keeping these members hidden. The order in
which we reveal the coefficients matters because the prescription
$\Lambda(q_{G_i})_i=Q$ couples the quadratic outputs.

\begin{lemma}\label{law}
Reveal successively the first-order data, the quadratic outputs and
$Y_{22}$, the linear outputs $\ell$, then the cubic outputs and
$Y_{33}$. With probability $1-o(1)$ the resulting history has the
following property. The remaining members are conditionally independent,
and each $g_{4,i}(z)$ has bias at most $2^{-\gamma n}$ at every nonzero
trace frequency for some constant $\gamma>0$.
The following conditional marginal laws have exponentially small
error in total variation outside histories of probability $o(1)$.
Conditional only on the first-order data, $Y_{22}$ is approximately
uniform over all matrix-valued homogeneous quadratics. Given the
history through $\ell$, the cubic part $R_{33}$ of $R_3$ and $Y_{33}$
are approximately independent uniform cubic arrays. If a single member
is also revealed at this stage, the comparison law is uniform on the
affine subspace defined by its cubic equation.
\end{lemma}
\begin{proof}
Each solution is sampled with constant weight on an affine space of
fixed size. Once its outputs are given, the constraints on members
separate by group. Thus the members are conditionally independent
once all the quadratic outputs have been revealed, and each subsequent
conditioning restricts the members separately.
The quadratic outputs before prescription are pointwise relatively
uniform to exponential accuracy by the single-fibre estimate and
$p^{N_2}=2^{o(n)}$. The product of $d$ such densities retains this
accuracy even after conditioning on the affine prescription, by taking
the ratio of upper and lower bounds. The map
$Y_{22}\mapsto XY_{22}+HQ$ is onto that affine space with equal fibres.
This gives the first replacement. Each observed linear value has
conditional mass at least $2^{-\eps_0 n}$ except with probability
at most $dp^k2^{-\eps_0 n}$, for any small fixed $\eps_0>0$.

First consider the joint character average on the original fibre
of $(q_i,\ell_i,T_{3,i})$ with nonzero cubic frequency.
Its squared modulus expands over two members. Under the uniform
$Y_{22}$ replacement the only terms involving this free array come
from the polarization with $B$. More generally for a signed tuple
of members let $R$ be their signed sum of partial inverses, restricted
to $\ker a$ modulo $x$. For a functional $H_*$ on degree $j$ forms
put $D_*=(H_*(y_i y^\alpha))_{i,|\alpha|=j-1}$.
It suffices to average over changes of the degree-$(j-1)$ array
satisfying $Yx=0$, with $aY$ arbitrary in the annihilator of $x$.
Orthogonality in these variables alone gives the upper bound
\[
                 1_{\{(D_*^{\,t}\otimes R)(B_ix)_i=0\}}
\]
on the modulus after averaging. Here the output of $R$ is taken
modulo $x$. The bound forgets every earlier phase. Averaging back
over earlier data, then applying the marked-position comparison
to this nonnegative quantity, gives a bound by a constant times
$p^{-\rk D_*\rk R}$ in the independent kernel model.
In particular we never require uniformity of $B$ conditional on the
whole list of lines. For $j=3$ the matrix is nonzero since every
monomial factors. The pair distance estimate gives exponentially
small second moment, enough for all $p^{O(k^3)}$ frequencies.
Partial Fourier inversion conditional on $q_i,\ell_i$ loses at most
$O(p^{N_2}2^{\eps_0 n})$ in bias, by expanding the two indicators
and dividing by their mass. Full inversion loses another $p^{N_3}$.
Taking $\eps_0$ small gives pointwise relative uniformity of $T_{3,i}$.

Now $(R_{33},Y_{33})\mapsto HR_{33}-XY_{33}$ is onto the cubic
output space with equal fibres. The same product comparison gives
the asserted cubic replacement, including with one row fixed since
the remaining outputs are independent given the preceding history.
This last version is used only after the quadratic history is drawn.

For the fourth-order bias use the unmarked cubic replacement.
Take joint frequencies with arbitrary earlier components and
$H_*(f)=\tr_{E/\F_p}(\lambda f(z))$, $\lambda\ne0$, in degree four.
The matrix $D_*$ is nonzero and determines $\lambda$ by quartic
surjectivity. Formula~\eqref{polar} gives exactly the preceding
contraction bound, now integrating $Y_{33}$ first. Conditional on the preceding history, $Y_{31}$ is fixed.
Its phase may vary with the members in the moment expansion, but has
modulus one and is independent of $Y_{33}$. We can therefore discard
it when bounding each term in modulus after integrating over $Y_{33}$.
After this integration the bound is independent of the linear and
quadratic histories. For rank below a fixed $B_0$ the number of
frequencies including the earlier ones is $p^{O_{B_0}(k^3)}$ by
rank factorization. Use the second moment again. For larger rank,
the final paragraph of the preceding section gives the $b$-th
absolute moment bound on good fibres
\[
 O(2^{-\Omega(bn)}+p^{-B_0\Delta_1/2}).
\]
First choose the even moment $b$ and the rank cutoff $B_0$ large
enough that the bound remains exponentially small after summation
over $p^{t+O(k^3)}$ frequencies. Then choose a sufficiently small
positive exponent for the bias threshold in Markov's inequality.
For each replacement we compare the probabilities of the union of
all failure events. Thus the exceptional fibres and the error in
total variation enter only once, outside the sum over frequencies. Finally conditioning on the three observed
outputs costs $O(p^{N_2+N_3}2^{\eps_0n})$, absorbed by decreasing
$\eps_0$. This proves the lemma.
\end{proof}

Put $R_4=\Lambda g_4(z)$. Given a history satisfying Lemma~\ref{law},
the probability of each value in $E^k$ is $q^{-k}$ up to an
exponentially small relative error, even if we reveal one member. Indeed a
nonzero frequency acts on at least $\zeta n-1$ unopened groups,
so the relative error is at most $q^k2^{-\gamma n(\zeta n-1)}$.

\subsection{Lifting the prescribed zeros}
Apply Hensel's lemma to $(\pi^{-4}Pf,\pi^{-2}\Lambda f)$ in $(W,y)$.
These functions are integral and reduce to
$(PXW+Pg_4(y),R_2(y))$. At $y=z$ the first determines $W_0$ uniquely,
and the diagonal blocks $PX|_L,J_2$ are invertible.
Thus an actual solution exists and the original differentials have
rank $d$ over the fraction field by the chain rule. More precisely
on the columns $(L,B+\pi DY_2+\pi^2DY_3)$ the determinant of the
Schur differentials has $\pi$-valuation $k$, by cancelling the
parameter and equation scalings.
Write $y=\widehat z+\pi\widehat z_1+\pi^2\widehat z_2+\pi^3\widehat z_3+\cdots$
with unramified digits. The second equation gives
\[
 J_2z_1=-R_3(z),\quad J_2z_2=-R_4-\beta,\quad
 XW_0=HR_4-g_4(z),
\]
where $\beta$ is determined by $z,z_1,R_2,R_3$ and their lifts,
including the carry of $\widehat R_2(\widehat z)/p$.
Thus $z_2$ and $R_4$ are affinely equivalent.

\subsection{Excluding additional zeros}
We must prove that this same lift makes every unspecified minor
nonzero. We begin by identifying the part of the fourth-order
coefficient that can affect a given minor.

For an unspecified position $F$ of corank $h>0$, eliminate the invertible block,
divide the remaining Schur complement by $\pi$ and repeat, using
fixed unramified lifts at each step. A change first occurring at a
given order passes at that order through the kernel-to-cokernel
compression, since both off-diagonal blocks have zero constant term
in adapted bases. Stop on reaching full rank. Orders one and two are
fixed by the history, and the order-three block is affine in $z_2$,
with linear part the successive compression of $P_FB(z_2)$.
It attains its geometric maximum rank except with probability at most
$(1+o(1))h/q$, by a nonzero maximal minor. The sum of these probabilities over all $Z$
positions tends to zero. At maximum rank every directional change vanishes after
one more compression, since in bases adapted to an invertible
maximal block a nonzero entry of the compressed change would give a
bordered minor with nonzero linear term along that direction. Thus the final compression $D_F$
of $P_F$ kills $B$, hence $\ker X$ since trivial velocities are killed
too. The unknown fourth-order contribution $B(z_3)$ disappears.
The order-four block of size $e\le h$ is therefore
\[
                     D_FW_0+D_F^0,
\]
where $D_F^0$ is known from the history and candidate $R_4$.

\paragraph{The exceptional direction.}
Lemma~\ref{plant} leaves one possible obstruction to applying the
fourth-order bias bound. A functional on the final block might be
represented by a single sampled differential. We deal with that
direction separately.
If $X_i=a\otimes x$ lies in $\im D_F^*$, say it survives.
It is unique by Lemma~\ref{plant} and induces a rank-one functional
on the block, since compression is by full-rank left and right maps.
We show that its value there is nonzero simultaneously wherever
it survives. Put $G=G_i$, $j=|G\setminus F|$. Survival requires
$x$ supported in $F\cap G$, $aA_F=0$ and
\[
 B(z)x\in\im A_F,\qquad aB(z)|_{\ker A_F}=0.
\]
By independence of the coordinates of $z$ these hold coefficientwise.
For fixed $A,G,F$ satisfying the support and left-null conditions,
in the independent marked comparison model the last two
conditions hold with probability $p^{-2k(h-1)}$. Given them, the matrix of
$\operatorname{pr}_{F^c}R_G B(y)x$ in its image is uniform of
size $(j-h+1)\times k$: the kernel of $\operatorname{pr}_{F^c}R_G$
on $\im A_F$ is the span of the common columns of dimension $r-j-1$.
Use the original one-member marginal from Lemma~\ref{transfer}
before making this comparison.

For $h\ge2,j\le2h$ the compatibility bound is summable over
the at most $n^{2j}$ choices at distance $j$. Otherwise $w=j-h+1\ge j/2$. For $j<4k$ the rank $l$ is
at least one except with probability $p^{-wk}$.
For $j\ge4k$ it is at least $k-b_0$, $b_0=\lceil C\log n\rceil$,
except with probability $O(p^{-b_0(w-k+b_0)})$ by counting kernel
subspaces. These bounds sum to $o(1)$ over all $i,F$ for large $C$.

For the following comparison enlarge the event to all $F\ne G_i$
satisfying the support and compatibility conditions, without asking
whether $F$ is sampled elsewhere. Cross-support excludes another sampled
position automatically. Reveal the marked member. First replace $R_4$ by a uniform vector,
then apply the marked cubic replacement. This compares the entire
event for this member: its block functional uses only $X_iW_0$,
known from $R_4$ and $g_{4,i}(z)$, and $D_F^0$. No other individual
fourth output is needed. Discard exceptional histories once, globally.
On good histories the total variation error is exponentially small
for the union over all eligible $F$ at a fixed mark, so we sum it
only over the $d$ marks. After replacing $R_4$, drop the fourth-order
bias indicator for an upper bound before applying the cubic comparison.
In particular the uniform cubic law is not conditioned on passing the
fourth-order bias test. Fix the earlier data,
$R_{33}$ and $R_4$. In the uniform conditional law we may vary
$Y_{33}$ by $v\lambda(y)$ with $av=1$ and $\lambda$ any cubic row
supported outside $F$. This preserves the marked equation since
$\lambda x=0$. It leaves every column in $F$ unchanged before the
$W$ correction, including all substitution terms through order four
(use entrywise lifts). Survival and all earlier compressions are fixed.
By \eqref{polar} the resulting change in the functional is precisely
\[
                       \lambda(z) R_G B(z)x .
\]
Its dimension over $\F_p$ is at least $t/k$ if $l\ge1$, since cubic
values multiplied by the $k$ linear coordinates span $E$ and no nonzero
linear form vanishes at $z$. If $l\ge k-b_0$ it is at least
$t-\binom{b_0+3}4$. Indeed, let $V_j$ denote the space of homogeneous
forms of degree $j$ and $U$ the span of the $l$ linear forms.
Evaluation induces a surjection
\[
 V_4/(UV_3)\longrightarrow E/\operatorname{ev}_z(UV_3).
\]
The source has dimension $\binom{k-l+3}4$.
On each coset the probability of zero is bounded by $p$ to the
negative dimension. Both $n^{8k}p^{-t/k}$ and
$Zp^{-t+O(\log^4 n)}$ remain negligible after summing over marks.

\paragraph{Right kernels.}
Return to the actual law given a good history. Reveal the unique
possible marked member for $F$ if present. For each candidate $R_4=b'$
use its compressions, ignoring failures already counted. If the single
line survives with nonzero value, its right direction cannot be in the
kernel. For every other projective direction $w$ test jointly
\[
 \Lambda g_4(z)=b',\qquad
 \big[D_FX^\dagger(Hb'-g_4(z))+D_F^0\big]w=0,
\]
where $X^\dagger$ is a right inverse on $\im X$ extended linearly.
A nonzero joint trace frequency gives coefficients
$\alpha\Lambda-(v\otimes w)D_FX^\dagger$ on $g_4(z)$. For $v=0$ this is a
nonzero relation. Otherwise multiplying on the right by $X$ gives
$-(v\otimes w)D_F$, nonzero by surjectivity and different from the
single line by the direction exclusion. Here $D_FX^\dagger X=D_F$.
At least $\zeta n-1$ unopened groups contribute, so by inversion the
joint probability is at most $q^{-k-e}+2^{-\Omega(n^2)}$.
Sum over $(q^e-1)/(q-1)$ directions and $q^k$ candidates. The resulting failure probability
per position is at most
\[
               1/(q-1)+q^{k+h}2^{-\Omega(n^2)}.
\]
Since $h=O(\sqrt n)$ and $2^{10n}\le q\le2^{160n}$ the sum over all
positions is $o(1)$. Testing the two equations jointly is essential:
conditioning on the common residual could destroy independence. All eliminated unit blocks now certify
nonvanishing at the same solution, even for determinants of valuation
larger than four.

\paragraph{Descent.}
Adjoin an inverse of the product of the unspecified minors and one
nonzero Jacobian minor to the specified equations over $\Q$.
The ideal is proper by the lift. The weak Nullstellensatz gives
a solution over $\overline{\Q}$, hence over a number field.
For any retained subfamily the local variety is smooth there,
and each released equation has nonzero differential on it.
The corresponding nonempty opens meet on the unique local component,
also retaining the other nonvanishings and independence. Taking an
algebraic point proves the subfamily assertion. Lemma~\ref{transfer}
now gives Theorem~\ref{main}.

%% file: weights.tex
\section{An upper bound using column degrees}\label{weights}
For a fixed number of nonbases, the product of all basis minors
distinguishes a matroid from every other matroid in the same class.
R\'onyai, Babai and Ganapathy \cite{RBG} studied polynomial zero
patterns over a fixed field. Nelson's integer subset-sum argument
\cite[Theorem~2.1]{Nelson} allows the representing fields to differ.
We refine the argument by
keeping track of the degree in each column. The gain comes from
bounding the dimension at a single column degree and controlling
how many such degrees occur.

This section is independent of the lifting argument. We change
notation for the rest of the section.
Here $r/n=p$ is bounded away from zero and one, $q=1-p$,
$D=rs$, $d=D-n+1$, $Z=\binom nr$. Define
\[
 c(p)=\frac32+\frac{p^2\ln p+q^2\ln q}{2pq},\qquad
 U=d\ln Z-D\ln n+Dc(p).
\]
\begin{theorem}\label{upper}
Let $R(n,r)$ count the labelled rank-$r$ matroids on $[n]$
representable over at least one field. Then $\ln R(n,r)\le U+\tfrac12 n\ln n+O(n)$, uniformly on
compact subintervals of $0<p<1$. The same upper bound with the
middle-rank parameters holds for $\ln R_n$.
\end{theorem}

\begin{corollary}
For these proportional ranks let $m$ be an integer with
\[
 d+\frac{D(\ln(D/n)+c(p)-1)-(n-1)\ln D+\tfrac12 n\ln n}
              {\ln(Z/D)}+C
 \le m\le Z/2 .
\]
For each compact subinterval of $(0,1)$ there is a constant $C$
such that, uniformly for $p$ in that interval and $m$ in the displayed
range, the probability that a uniform $m$-set of positions is the full
set of nonbases of a matroid representable over at least one field
is at most $e^{-\Omega(n)}$.
\end{corollary}
\begin{proof}
For $m=d+x$ with $x=O(n\ln n)$, Stirling's formula gives
\[
 \ln\binom Zm-U=x\ln(Z/D)+(n-1)\ln D+
 D(1-c(p)-\ln(D/n))+O(\ln^2 n).
\]
Compare the first allowed integer with Theorem~\ref{upper} and use
monotonicity of the binomial coefficient up to $Z/2$.
\end{proof}

\subsection{Products of minors with prescribed column degrees}
We call the vector of degrees in the $n$ columns the \emph{weight}
of a product of minors. It records how often each label occurs in
the product.
Write $l=n-1$ and $G=\prod_{i\le r<j\le n}(j-i)$.
Products of $v$ maximal minors of a generic matrix have rational
span of dimension at most
$H(v)=\prod_{i\le r<j\le n}(v+j-i)/G$.
More precisely the dimension at fixed column degrees $\alpha$ is
bounded by the number of semistandard tableaux of rectangular
shape $(v^r)$ and content $\alpha$. Indeed sort each column of
labels. At a row violation $a_i>b_i$ in adjacent columns alternate
over the last $r-i+1$ labels of the former and the first $i$ of the
latter, preserving relative orders in each part. This alternating
sum on $r+1$ vectors vanishes. Every other nonzero term decreases
the first changed column lexicographically and preserves content.
The count for general shape $\lambda$ is
$\prod_{i<j}(\lambda_i-\lambda_j+j-i)/(j-i)$ by the Weyl dimension
formula, or by summing recursively over interlacing shapes after
removing the largest letter.

We claim that for $v\asymp Z$ the dimension at any one weight is at most
\begin{equation}\label{weight}
                  H(v)(C\sqrt n/v)^l .
\end{equation}
Let $P$ be the Gelfand--Tsetlin polytope of interlacing rows with
top row $(1^r,0^s)$, in its $D$ free coordinates. Integer points of
$vP$ encode the successive shapes, with weights the differences of
consecutive row sums. Its volume is $1/G$ by the preceding formula.
Push uniform volume on $P$ to the first $l$ weights, retaining the
last as determined by their sum. Take the continuous interior representative given by fibre volumes. The density $f$ is log-concave by
Brunn--Minkowski and symmetric under permutations of all $n$ weights
by symmetry of Schur polynomials and passage to Riemann sums.
The last weight has the $\mathrm{Beta}(r,s)$ distribution.
Indeed the penultimate row has one free coordinate $x$, the last
weight is $1-x$, and the dimension formula on the remaining rows
gives slice density proportional to $(1-x)^{r-1}x^{s-1}$ by taking
the leading coefficient (the other factors are independent of $x$).

Write $b=p\mathbf1$, $M=f(b)=\max f$. For a random weight $W$ each
centered coordinate has variance $\asymp 1/n$ and fourth moment
$O(n^{-2})$ by the beta moments $\E W_i^j=(r)_j/(n)_j$ with rising
factorials. Interpolation and Cauchy--Schwarz give
$\E\|W-b\|_1\gtrsim\sqrt n$ and $\E\|W-b\|_1^2=O(n)$.
Thus the norm exceeds $c\sqrt n$ with probability bounded below.
Log-concavity at midpoints with $b$ implies
$\int\sqrt{f/M}\le2^l/M$, so the probability of $f(W)<Me^{-Al}$
is at most $2^le^{-Al/2}$. For large constant $A$ choose $w$
satisfying both the norm lower bound and $f(w)\ge Me^{-Al}$.
The decreasing rearrangement of $w-b$ has partial sums at least
$c'\min(j,n-j)/\sqrt n$ by concavity, since their maximum is
$\|w-b\|_1/2$. By majorization the permutation hull contains
the section $\sum y_i=r$, $|y_i-p|\le c'/\sqrt n$.
In the first $l$ coordinates this has volume at least
$(c''/\sqrt n)^l$: successive centered coordinates can each be
chosen in an interval of length $c'/\sqrt n$ keeping the running
sum in the same symmetric interval. The density on the hull is
at least $Me^{-Al}$, proving $M\le(C\sqrt n)^l$.

To compare with the lattice, replace the last free coordinate on
each row by the sum of its free coordinates, then use row-sum
differences instead of sums, accounting for the forced entries.
This is an affine unimodular change with the first $l$ weights as
coordinates. Attach centered unit cells in these coordinates.
Restored free coordinates move by at most $n$. Translate every
free entry $i$ on row $j$ by $4n(n+j-2i+1)$, replacing the forced
$v$ entries by $v+16n^2$. Every nonconstant interlacing inequality
gains slack at least $4n$ before the cell perturbation. Thus disjoint
cell interiors lie in $(v+16n^2)P$ and for a common original weight
in one translated unit weight box. Their total volume is at most
$(v+16n^2)^{D-l}M/G$. Since $Dn^2/v=o(1)$ this proves \eqref{weight}.

\subsection{Counting matroids over all fields}
\paragraph{Separating the matroids.}
Fix $m$ and consider all rank-$r$ representable matroids on $[n]$
with $m$ nonbases. For each such matroid take the product of its
$Z-m$ basis minors. This product is nonzero on every representation
of that matroid and vanishes on every representation of any other
matroid in the class, since the two basis sets have equal size.

For each matroid multiply its product by $J$ auxiliary products,
each consisting of $L$ of its basis minors. Choose these auxiliary
products to have distinct weights within each matroid. If there are
$N$ matroids in the class, all $2^{NJ}$ subset sums of the resulting
integer polynomials are distinct. Indeed, suppose two sums agreed.
Cancel their common terms and choose a matroid that still occurs.
Evaluate at a representation of that matroid after multiplying its
columns by independent indeterminates. Only the terms for this matroid
survive. Their distinct weights give distinct monomials with nonzero
coefficients, a contradiction in any characteristic. This extends the
integer subset-sum argument of \cite{Nelson} to several weights per matroid.

If the rational span has dimension at most $B$, project injectively
to at most $B$ ordinary coefficient coordinates. For $v=Z-m+L$,
\[
 2^{NJ}\le (1+2NJ(r!)^v)^B,\qquad
 \ln N\le\ln B-\ln J+O(n),
\]
using $N\le2^Z$, $J\le(L+1)^n$ and $L\le Z$.

\paragraph{Matroids with few nonbases.}
Suppose first $m\le A Z\ln n/n$ with $A$ fixed. The base polytope
$Q$ in the first $l$ coordinates has volume at least $\exp(-O(n))$.
Here is an elementary verification. The hypersimplex contains the
section $|y_i-p|\le c$ of volume $\ge c^l$ by the running-sum
argument. Choose a uniform point in that section and express it as
a convex combination of hypersimplex vertices (use a triangulation).
Randomly permute labels before the decomposition and undo the
permutation afterwards. By symmetry the expected weight on missing
vertices is $m/Z$. Redistributing that weight onto a basis shows
that $Q+[-\eta,\eta]^l$ has volume at least $c^l/2$ for
$\eta=2A\ln n/n$. Adding coordinate segments successively expresses
this volume as
\[
 \sum_{I\subseteq[l]}(2\eta)^{|I|}\operatorname{vol}(\pi_{I^c}Q).
\]
All projection volumes are at most one. The sum for
$|I|>C n/\ln n$ is below $c^l/4$ for large $C$ by the binomial bound.
Some remaining projection has volume at least $\exp(-O(n))$.
Each coordinate has a unit segment in $Q$: for each label and the
last one, some two bases differ just by exchanging these labels,
since otherwise at least $\binom{n-2}{r-1}$ positions would be missing.
The same holds in projections retaining that coordinate. In dimension
$j$ the fibre length over the projection is concave with maximum
at least one, so integrating its superlevel volumes gives at least
$1/j$ times the projected volume. Restoring the omitted coordinates
costs at most $n^{Cn/\ln n}$, as claimed.

Set $L=\lceil Z/n\rceil$. There are at least
$\operatorname{vol}(Q)(L-l)^l$ lattice points of $LQ$.
For example triangulate with lattice vertices and count interior
points of each dilated simplex. In homogeneous coordinates each
half-open fundamental parallelepiped with coefficients in $(0,1]$
contains $l!$ times the simplex volume in lattice points, of heights
at most $l+1$. Adding nonnegative integer vertex combinations to
height $L$ gives at least $\binom{L-1}l$ points per representative.
Each weight is a sum of $L$ bases by the matroid partition theorem
\cite[Theorem~1]{Edmonds}: replace each element by the specified number of
parallel copies. The rank inequalities hold with multiplier $L$
by membership in $LQ$, and the total size is $Lr$.
Thus $J\ge(c_0L)^l$ is available. Each column degree of the original
product is between $pZ-m$ and $pZ$, so by \eqref{weight}
\[
 B\le H(v)\big(C\sqrt n(m+L+1)/v\big)^l .
\]
Euler--Maclaurin applied to $\sum_{j<k}\ln(j!)$ gives
$\tfrac12k^2\ln k-\tfrac34k^2+\tfrac k2\ln(2\pi)+O(\ln(k+1))$.
Subtract the values at $r,s$ from that at $n$ to get
$\ln G=D\ln n-Dc(p)+O(\ln n)$. Hence
\[
 \ln N\le U+\tfrac l2\ln n+d\ln(v/Z)+l\ln(1+m/L)+O(n).
\]
The two variable terms sum to $O(n)$ from above since, for $x=m/L$,
they are at most $C_1n-c_1nx+n\ln(1+x)$.

\paragraph{The remaining layers.}
For larger $m$, first suppose the support graph of a basis chart is
connected. Take a spanning
tree of the bipartite support. The chart basis and the single
exchanges on tree edges have affinely independent weights by leaf
removal. Use all degree $L'=\lfloor Z/n^2\rfloor$ products of these
$n$ bases, giving $J=\binom{L'+l}l$. Use the full dimension
$H(Z-m+L')$. Stirling's formula gives $\ln J=l\ln Z-3n\ln n+O(n)$, whereas
\[
 D\ln((Z-m+L'+n)/Z)\le -Apq\,n\ln n+O(1).
\]
Thus $A\inf pq>3$ on the fixed compact interval suffices.
Summing layers adds $O(n)$.

\paragraph{Disconnected matroids and the sum over ranks.}
A disconnected support graph gives a labelled direct sum. For block
sizes $b_i$ and ranks $r_i$ use the crude bound from $J=1,L=0$,
$\ln R(b_i,r_i)\le r_i(b_i-r_i)b_i h(r_i/b_i)+O(b_i^2)$,
where $h(p)=-p\ln p-q\ln q$. If the largest block has size $n-j$,
concavity of $h$ bounds the sum of the leading terms by
$[D-\min(r,s)j/2]nh(p)$: for each block put $x=r-r_i$,
$y=s-b_i+r_i$ and use $2xy\le sx+ry$.
For $j\ge C\ln n$ this suffices even allowing $n^{2n}$ partitions
and rank assignments. Otherwise apply the connected bound to the
largest connected block and the crude bound elsewhere. In the expansion
\[
 U=Dnh(p)-\tfrac32D\ln n+
 D[c(p)-\tfrac12\ln(2\pi pq)]-n^2h(p)+\tfrac12 n\ln n+O(n)
\]
the terms after the first change by $O(jn\ln n)$ for that block,
while the other blocks contribute $O(j^3+j^2)$. Together with the
$O(n\ln n)$ cost of partitions and ranks these terms are
$o(jn^2)$, absorbed by the leading loss for $1\le j<C\ln n$. Finally $pqh(p)$ has a strict maximum
with negative second derivative at $1/2$. The other displayed smooth
terms are symmetric with second derivatives $O(n^2\ln n)$ on compact
subintervals. The crude bound excludes the ends. This proves
Theorem~\ref{upper} after summing over ranks.

%% file: estimates.tex
\section{Proof of Lemma~\ref{root}}\label{estimates}
We work throughout with fixed $p$. The overlap estimates concern
two matrices tested at the same positions. The velocity estimates
concern a fixed matrix and its first-order perturbations. In both
cases we first contract a random set of columns, then combine
estimates from many contractions whose normal spaces form a direct sum.

\paragraph{Typical matrices.} A uniform matrix has full row rank
with exponentially high probability. In a fixed invertible basis chart
the remaining entries are independent uniform, so isolated rows or
two rows with no common nonzero neighbour are exponentially unlikely,
as is a zero column. Equivalently one can expose the first
$r+\lceil\log^2 n\rceil$ columns to find a basis and use the untouched
columns for connectivity. Minimum weights follow by summing over
vectors of weight at most $\eta n$ for small $\eta$, each with membership
probability $O(p^{-\min(r,s)})$. Coranks use the union bound
$4Zp^{-h^2}$ for corank at least $h$, by counting kernel subspaces.
The mean corank-one density differs from $c$ by $O(p^{-r})$.
Its variance is exponentially small by conditioning on common columns
of two positions as in the common-basis estimate.

\subsection{Contraction and amplification}
Use $a=\lceil30000\log n\rceil$ or $\lceil n^{.04}\rceil$.
Contract a uniform prefix $P$ of $r-a$ independent columns, leaving
$N=s+a$ columns $H=U_PA_{P^c}$, where $U_P$ is a row basis of the
annihilator. For fixed indices conditional on prefix independence
this is uniform. A velocity becomes $Y=U_PBL_P$ where $L_P$ has
identity rows on $P^c$ and subtracts the prefix coordinates of
the remaining columns in a fixed adapted basis. This follows by
differentiating elimination. The corank and differential test on
a completion are unchanged up to a nonzero factor.

Put $u=\lceil C a\log n\rceil$, $L=3u$ with $C$ sufficiently large.
For typical matrices and every row subspace of codimension $u$,
the proportion of independent prefixes whose annihilator meets it
nontrivially is at most $n^{-15}$ (denominator all prefixes).
Indeed expose a random ordering to codimension $L$.
At codimension $b\ge L$ no $w$-space, $1\le w\le u$, in the quotient
contains $2w$ remaining columns, except on paths of superpolynomially
small probability: at each step the bound is
$\sum_w4n^{2w}p^{-w(b-w)}$. At $L$ every hyperplane has fraction
at most $(1+L^{-2})/p$ by Hoeffding and a union bound over $p^L$.
Prefix dependence up to this point has probability $O(p^{-L})$.
By Markov these exceptions occupy at most $n^{-30}$ of paths for
typical matrices, independently of the subspace chosen.
Track the dimension $w$ of the image of its annihilator, initially
$u$. At step $j$ it drops with probability at most $2w/(n-j)$.
Killing exceptional paths, the conditional mean of $e^{-\theta w'}$
is bounded by $\exp(-[\theta-2(e^\theta-1)/(n-j)]w)$.
Iterating backwards from $\theta=1$ leaves a positive constant at
the start since $\sum_{j<r}(n-j)^{-1}=O(1)$.
Hence the surviving mean of $p^{-w}$ is $e^{-\Omega(u)}$.
Of the remaining normals at most $p^{L-w}$ annihilate this image,
each surviving the next $L-a$ draws with probability at most
$((1+L^{-2})/p)^{L-a}$. This proves the assertion.

If a basis-invariant local event has probability at most $Q$ for
a uniform contracted matrix, its occurrence on at least $\rho\ge n^{-6}$
of the independent prefixes (as a fraction of all prefixes) in a
typical matrix has probability at most
\begin{equation}\label{amplify}
 (8Q/\rho)^l,\qquad l=\lfloor(r-u)/a\rfloor .
\end{equation}
Indeed $l$ random prefixes can then be chosen witnessing the event
with annihilators in direct sum with probability at least $(\rho/2)^l$.
Conversely for fixed indices enumerate at most $4p^{a(r-a)}$ annihilator
spaces per prefix. Their projections are independent by direct sum,
and each projection vanishes on its prescribed prefix with probability
$p^{-a(r-a)}$.
The local test can depend on fixed auxiliary data for that prefix.
For random $B$ at fixed typical $A$ use $(2Q/\rho)^l$ since the
stacked projections of $B$ are independent and each $L_P$ has full
column rank.

Except on $n^{-12}$ of all prefixes we may require independence
and the following conditions by Markov. At the smaller scale every
$g=10000$ columns are independent by $O(n^gp^{g-a})$.
At the larger scale every pair is independent and all nontrivial
empirical column characters have modulus $\le n^{-.35}$ by Hoeffding
and a union bound over $p^a$ characters.

\subsection{The fine overlap tail}
For arbitrary fixed weights in $[0,1]$ on $a$-sets, consider the
weighted mean of the corank-one indicator minus its expectation
on a uniform smaller-scale matrix. For each summand subtract its
projections through order $g$: the component on a set $I$ of columns
is $\sum_{J\subset I}(-1)^{|I|-|J|}\E[f\mid H_J]$, with inclusion
allowing equality. On the independence event just imposed the
correction is $O_g(a^gp^{g-a})$, since conditioning on any $j\le g$
independent columns changes the expectation by $O(p^{j-a})$.
The residual is bounded by $O_g(a^g)$ and has conditional mean zero
given any $g$ columns, under the unrestricted product law.
In an even moment $b\sim n^{.997}$ of the average each contributing
set must therefore share at least $g+1$ columns with the others.
At least $(g+1)b/2$ slots repeat earlier draws. Exposing sets
successively, choosing the repeated slots and bounding their
conditional probabilities gives a moment at most
\[
 O_g(a^g)^b\big(O(ba^2/N)\big)^{(g+1)b/2}
 \le n^{-(15-o(1))b}.
\]
Let $\mathcal G$ be the event that every $g$ columns are independent
and let $F$ be the original centred weighted average. Applying Markov's
inequality to the residual under the unrestricted product law and
using the correction bound on $\mathcal G$ gives
\[
 \Pr(\mathcal G\cap\{|F|>n^{-5}\})\le \exp(-\Omega(n^{.997}\log n)).
\]
We amplify this joint event, discarding exceptional prefixes separately.
Use the fixed first matrix's indicators as weights. Averaging over
prefixes recovers $z$ and the expected term is $c^2+O(n^{-10})$
up to discarded prefixes. A deviation $3n^{-4}$ triggers at least
$n^{-5}$ of prefixes. Equation~\eqref{amplify} gives the first tail.

\subsection{Rank comparisons and the coarse overlap tail}
Here $a=\lceil n^{.04}\rceil$, $\theta=n^{-.12}$ and
$\lambda=20\ln n/a$. Sampling the $a$ columns with replacement changes the probability by at most
$O(a^2/N)$, also in pools of size $\Omega(N)$.
Distinct empirical characters of a block with bias at most $n^{-.34}$
have pairwise inner products of modulus at most $n^{-.34}$.
At most $2/\theta^2$ can correlate above $\theta$ with a fixed
bounded function of modulus at most one, by the Gram matrix bound.

For two blocks of heights $e_1,e_2$ sampled at common indices let
$\rho_{uv}=\E\chi(uH_j+vH'_j)$ and
$M_{uv}=p^2\Pr(uH_j=vH'_j=0)$. For either block track the probability
of the desired terminal rank under uniform future draws, as a
function of current rank. Its increment is a predictable factor
of modulus at most one times the indicator of landing in the current
span minus the uniform probability. Thus the error in the product
of the terminal probabilities relative to independent uniform blocks
is at most $a$ times the sum of marginal character bounds plus
\begin{equation}\label{rank}
 p^{-e_1-e_2}\sum_{u,v\ne0}|\rho_{uv}|\sum_{i<a}M_{uv}^i.
\end{equation}
Indeed expand the product increment, then both centered indicators
by annihilator characters. At step $i$ the normalization factors
are at most $p^{i-e_j}$ and the chance both normals have survived
is $(M_{uv}/p^2)^i$. The one-block error likewise is bounded by
$p^{-e}\sum_{v\ne0}|\rho_v|\sum_{i<a}(p\Pr(vH_j=0))^i$.

Take $e_1=e_2=a$ and both marginal biases at most $n^{-.35}$.
If the joint corank-one probability exceeds $c^2+\delta$,
\eqref{rank} is at least $\delta/2$. Pairs with all nonzero
rescalings of the two characters bounded by $\theta$ have
$M_{uv}\le1+O(\theta)$ and contribute $O(a\theta)=o(\delta)$.
For every $v$ there are only $O(\theta^{-2})$ remaining $u$
by the Gram bound. Those with $M_{uv}\le p(1-\lambda)$ contribute
$O(a\theta^{-2}(1-\lambda)^{a-1})=o(\delta)$.
For the others the zero indicators disagree on at most $3\lambda/p$
of columns. For fixed $v$ all such $u$ are proportional since two
independent forms disagree in zero status with probability
$2(p-1)/p^2+O(n^{-.35})$. As $M_{uv}\le p(1+O(n^{-.35}))$,
there must be at least $n^{-.02}p^a$ distinct $v$ with predictors $u(v)$.

Given $H$, record $O_p(a)$ sampled predictor pairs approximating
the disagreement probability over this list for every possible
column pair to within $1/(16p)$, possible by Hoeffding and a union
bound over $p^{2a}$ pairs. Store explicitly the $O(\lambda N)$
columns with list error above $1/(8p)$. On the rest enumerate
candidates for the second column with sample error at most $3/(16p)$.
Their list error is at most $1/(4p)$. For a uniform candidate the
mean list error is at least $1/p$ and the variance at most
$p n^{.02}/p^a$ by independence on distinct projective directions.
There are only $O_p(n^{.02})$ candidates by Chebyshev. Thus the
second block costs $O_p(a^2+\lambda Na+N\log n)=O(n\log n)$
field symbols. A global deviation $3\delta$ triggers at least
$n^{-5}$ good prefixes. Use \eqref{amplify} with
$Q=p^{-aN+O(n\log n)}$ and $laN=D+O(n^{1.04}\log n)$.

\subsection{Velocities}
For each projective row $w$ restrict to the pool $wH_j=0$, and
write $C$ for $H$ in coordinates on that hyperplane. Append $wY$
to obtain $\widetilde C$. The signed corank-one mean on completions
is the sum over $w$, weighted by the probability of drawing all
columns from that pool, of
\begin{equation}\label{signed}
 \Pr(\rk C_I=a-1)-\frac p{p-1}\Pr(\rk\widetilde C_I=a).
\end{equation}
Indeed full bottom rank gives a unique normal, and full augmented
rank detects the velocity. Pool weights are $(1+o(1))p^{-a}$
and $C$ has bias $O(n^{-.35})$ by expanding the pool indicator.
The two terms cancel in the uniform model.
If no nonzero augmented row vanishes on more than $1-\lambda$ of
the pool, the one-block comparison bounds the difference by
$o(\delta)$. Rows with all rescaled biases at most $\theta$ contribute
$O(a\theta)$, and only $O_p(\theta^{-2})$ other rows occur by fixing
the appended coefficient and using the Gram bound. Their total contribution is
$O_p(a\theta^{-2}(1-\lambda)^{a-1})$.
Consequently a local absolute signed mean above $c\delta/3$ supplies
a list of density $\gamma\ge n^{-.02}$ of rows $w$ predicting
$wY_j=v_wH_j$ on all but a $\lambda$ fraction of their pool.

Write $d_j$ for the list probability of $wH_j=0$. Pairwise independent
zero indicators on uniform rows give
$\sum_j(d_j-1/p)^2\le1/(p\gamma)$ by Bessel's inequality applied
to the normalized list indicator. Store explicitly $O(p/\gamma)$
columns with $d_j<1/(2p)$ and $O(\lambda N)$ with joint pool and
error probability above $1/(32p)$. Sample $O_p(a)$ predictors
approximating all $Np^a$ joint errors within $1/(32p)$.
Candidates with sample error at most $1/(16p)$ have conditional
list error at most $3/16$ given the pool. For uniform candidate
the mean conditional error is $1-1/p$ and variance at most
$2p^2/(\gamma p^a)$ by projective directions. Again encoding costs
$O(n\log n)$ symbols. Apply the velocity version of \eqref{amplify}
with $\rho\gtrsim\delta$, since a global bias $\ge\delta$ in modulus
requires this fraction of local tests above $c\delta/3$ in modulus.
Uniform matrices project uniformly to the quotient, giving
$p^d(2p^{-aN+O(n\log n)}/\rho)^l\le p^{O(n^{1.96}\log n)}$.

\paragraph{Mixed tests.}
Require that on all but $O(n^{-6})$ prefixes the stacked blocks
$(H,H')$ and, separately for each nonzero velocity, $(H,Y)$ and
$(H',Y')$, have bias $\le n^{-.25}$. For velocities require existence
of a representative with this property. Discard the already exceptional prefixes of the fixed block first. The local failure bound is
$p^{2a}\exp(-\Omega(n^{.5}))$ by Hoeffding for characters involving
the new random block. Equation~\eqref{amplify} gives the stated
exceptional fractions. In the joint pool $wH=w'H'=0$ the bottom
blocks in hyperplane coordinates have joint bias $O(n^{-.25})$.
Except for $\operatorname{poly}(n)p^{-a}$ of normal pairs, each
individual augmented block for a nonzero velocity has bias $O(n^{-.10})$ there. Indeed
an offending character would give correlation above a constant
times $n^{-.10}$ between $\chi(bwY)$ for $b\ne0$ and a joint bottom
character with second coefficient proportional to $w'$. Zero second
coefficient is excluded by the $(H,Y)$ test, and the Gram bound
leaves only polynomially many $w'$ per $w$. Reverse the sides as well.
For any choice of bottom or augmented blocks apply \eqref{rank}.
Fixing both appended coefficients, the joint bottom Gram bound
leaves only polynomially many pairs with some rescaling exceeding
a sufficiently large multiple of $n^{-.10}$. Their contribution
is $\operatorname{poly}(n)p^{-a}$ since $M_{uv}\le p(1+O(n^{-.10}))$.
The remaining terms and the marginal errors contribute $O(an^{-.10})=o(\delta)$.
Expand the product of \eqref{signed}, omitting the second term
for a zero velocity. At least one side cancels in the uniform law.
The joint pool weights are uniformly $(1+o(1))p^{-2a}$, by the
joint bottom bias. Summing and dividing by $z\ge c^2/2$ proves the claim.

\subsection{Detection}
For the affine test contract $r-3$ columns. A positive proportion
of prefixes are independent and have $\Omega_p(n)$ representatives
of each projective point in the quotient for typical $A$.
The independence proportion concentrates by the common-column
variance argument, and coverage follows by multinomial tails.
For any lift modulo $p^2$ choose one representative of every point.
Some collinear triple must fail to lift as collinear. Otherwise
normalize the frame consisting of the origin, the two points at
infinity of the axes and $(1,1)$. Horizontal and vertical projections
fix the points $(1,0),(0,1)$ and the diagonal determines the point
at infinity of slope one. From $(a,0)$ intersect its slope-one line
with $y=1$ and project vertically to get $(a+1,0)$. All intersections
are unique since transverse modulo $p$. After $p$ steps this gives
$(p,0)$ instead of the origin modulo $p^2$. Averaging choices yields
$\Omega_p(n^3)$ failing triples per good prefix. They give corank-one
positions with $c_G+X_Gv\ne0$ for the lift $\widehat A+p\widehat v$,
by Schur elimination. Uniform prefix and completion sampling proves
the affine estimate.

For the linear test hide a uniform position. At size $M$ and middle
rank $b$ delete a uniform column outside the hidden set when
$b=\lfloor M/2\rfloor$ and deletion keeps a middle rank; otherwise
dualize, complement the hidden set and delete outside it. Duality
in a basis chart sends $[I\mid H]$ to $[-H^t\mid I]$ and preserves
corank, differential detection and triviality of velocities by
complementary minors. Conditional on the revealed index history
the hidden set remains uniform among consistent positions.
Unconditionally the row space at each step is uniform conditional only on preservation of rank so far,
by uniform full-rank matrices and duality. We count a path with a zero column as exceptional, but do not
condition the next step on the absence of zero columns. At each step
the probability of rank loss or a zero column is $p^{-\Omega(M)}$. Stop at even $K\asymp n^{.001}$.

We justify two uniform tests on this path. First suppose only column
$e$ moves, by $v$ independent of that column. Given its inclusion
contract $b-L$ other columns with $L=\lceil\log^2 M\rceil$.
The two-dimensional span stays independent with probability bounded
below by $\prod_{j<b-L}(1-4/(M-1-j))-o(1)$, by the subspace
occupancy estimate above with dimension two. At the endpoint all
nontrivial character biases on remaining other columns are $\le L^{-3}$
by Hoeffding. By Markov's inequality and a union bound over $e$, outside a
set of matrices of probability $O(M^{-4})$ the fraction of exceptional
prefixes is at most $M^{-10}$, uniformly in $v$. There are $p^{L-2}$ distinct
normals evaluating to zero and one on the two projected columns.
For each, the next $L-1$ columns span exactly its hyperplane with
probability at least
\[
 p^{-(L-1)}\prod_{i=0}^{L-2}(1-p^{i-(L-1)}-O_p(L^{-3}))
 \ge c' p^{-(L-1)}
\]
by expanding subspace indicators and allowing $O(L/M)$ for depletion.
These events are disjoint and detect the motion with total probability
bounded below.

Second, at size $K$, with probability $1-o(1)$ a positive proportion
of positions are bases in whose charts every three rows of outside
columns cover $\F_p^3$. Use the common-column variance bound for
bases and $K^3p^3(1-p^{-3})^{K/2}$ conditional on a basis.
If no corank-one position within three exchanges detects the motion,
in any such chart kill the basis velocities. On each triple of rows
all collinear triples of projective points retain incidence over
$\F_p[\epsilon]/(\epsilon^2)$ by the differential tests. Use basis
columns outside the triple for completion. After diagonal normalization
fixing $(1,1)$, the same frame construction as above fixes the entire
prime-field axis, then the diagonal and by projections the whole
affine plane. Permute charts to include infinity. Duplicate points
are fixed by two transverse lines as well. Thus on each triple all
nonzero projected columns are projectively fixed modulo diagonal
row motions. Zero entries have zero velocity by including a nonzero
entry of their column. Ratios of velocity to entry on any two
nonzero rows differ by a quantity depending only on the row pair.
Every triple has a common nonzero column, so these differences are
differences of row potentials. The remaining velocities are column
scalings. Hence any nontrivial velocity is detected on a fraction
$\Omega(K^{-6})$ since a witness serves at most $O(K^6)$ bases.

With probability tending to one over the root, at least half the
paths have all these properties by summing the errors and Markov.
If deletion makes a nontrivial velocity trivial, subtract an extension
of the trivial motion at the parent. Only the deleted column moves,
so the first test applies there. Otherwise the terminal test applies.
At each node the detection fraction is the conditional probability
of the original event, hence a bounded martingale. Stop on first
reaching a sufficiently small constant times $K^{-6}$ or at the end
(on a failed operation use the original conditional probability).
No future path condition is imposed on this martingale. On every good
path it reaches threshold, proving the desired root bound uniformly.
This completes Lemma~\ref{root}.

%% file: range.tex
\section{A uniform extension to smaller ranks}\label{range}
When $r=o(n)$, the two factors of the differential $aBx$ have
different dimensions. The weighted moment bound in
Section~\ref{sampling} then gives too weak an estimate for the number
of exceptional velocities in a coset. We recover the required bound
by conditioning on the left normal after contraction.
\begin{theorem}\label{wide}
Fix $\epsilon>0$ and suppose $\min(r,n-r)\ge n^{2/3+\epsilon}$.
Let $S$ be a uniformly chosen family of $(r-1)(n-r-1)$ positions.
With probability $1-o(1)$, every subfamily of $S$, including $S$
itself, is the full set of nonbases of a transverse representation
over a number field. The error is uniform over the indicated ranks.
\end{theorem}
\begin{proof}
Duality reduces to $r\le n/2$ (complementary minors in a basis
chart preserve transversality). We may decrease $\epsilon$ to be
less than $1/12$. Write $\beta=1/3-\epsilon$ and choose
\[
  \max(\beta,1/4)<e<\alpha<\theta<1/3,\qquad
  a=\lceil n^\alpha\rceil,\quad \eta=\exp(-n^e),\quad \delta_*=n^{-e}.
\]
We keep $p=101$. The key improvement below is to replace the
weighted tail bound $\exp(-\Omega(r^2))$ by $\exp(-\Omega(rn))$.

\paragraph{Roots and contractions.}
The row code has minimum weight $\Omega(n)$, the dual at least
$c_0r/\log(\exp(1)n/r)$ for a small absolute $c_0$, by the same volume bound.
A fixed nonzero dual word of that weight is supported in a uniform
position with probability at most $(r/n)^{c_0r/\log(\exp(1)n/r)}
=2^{-\Omega(r)}$. A fixed nonzero row word vanishes there with
probability $2^{-\Omega(r)}$. Take a union bound over at most $p^{2\zeta r}$ words in a fixed
subspace of dimension at most $2\zeta r$ in the corresponding code.
Thus all short-support proofs work with $\zeta r$ in place of
$\zeta n$. For cross-support use distance at least $r/4$ and at
least $r/16$ nonzero difference entries, except with probability
$2^{-\Omega(r)}$. Use the corank bound $h\le\sqrt{2\log Z}$
and choose the smallest $t=u^4$ as before with
$t\log p\ge10\log Z$. In particular $k=O((r\log n)^{1/4})$
and $k^3=o(r)$. The variance estimates for the root use
$2^{-\Omega(r)}$ in place of exponentially small errors in $n$.

The prefix extraction proof still works at the two original scales,
with $N=\Theta(n)$ and $l=\Theta(r/a_0)$ for the respective
height $a_0$. Thus the fine tail is
$\exp(-\Omega(rn^{.997}))$, the coarse tail is
$p^{-D+O((rn^{.96}+n^{1.04})\log n)}$, and mixed exceptions cost
$\exp(-\Omega(rn^{.46}))$. These suffice for the same second moment
since $D\asymp rn$, $pc>1$ and the middle overlap costs
$\exp(O(Dn^{-.01}))$. The mixed test retains its original height $\lceil n^{.04}\rceil$ and need only be $o(1)$ here.
For detection first delete uniformly outside the hidden set to size
$2r$, then apply the middle-rank argument. At size $M\ge2r$ the
single-column argument gains the inclusion factor $r/M$; its
contraction product stays bounded below since $r\le M/2$.
During this deletion phase the probabilities of a zero column and
rank loss at size $M$ are respectively $O(Mp^{-r})$ and
$O(p^{-(M-r)})$. Their sum over the steps is $o(1)$, since
$M-r\ge M/2$ and $r\gg\log^2 M$.
We get detection
$\Omega(\min(r/n,n^{-.006}))=\Omega(n^{-\beta})$.
The affine obstruction still has constant probability.

At the new scale $a$ take $u_*= \lceil C a\log n\rceil$ and
$L=3u_*$. Use final hyperplane fraction $(1+1/L)/p$, which costs
only a constant in the survival product. The tail bound
$2p^L\exp(-\Omega(n/L^2))$ and the occupancy bounds are
$\exp(-\Omega(a\log n))$ since $3\alpha<1$.
Consequently the direct-sum exception is $\exp(-\Omega(a))$,
and \eqref{amplify} applies even to $\rho$ a constant times $\eta$.
Require also, outside $\exp(-\Omega(a))$ of prefixes, that
every column pair of $H$ is independent and all character biases
are at most $n^{-\theta}$, by Hoeffding since $1-2\theta>\alpha$.
For each projective $w$ the pool $wH=0$ then has size
$N(1/p+O(n^{-\theta}))$ and weight $(1+o(1))p^{-a}$.

\paragraph{Stronger weighted moment.}
For any fixed weights as in Lemma~\ref{plant}, we claim
\[
                  \Pr_v(|b_w(v)|>\eta)\le \exp(-\Omega(rn)).
\]
Here the subscript on $b_w$ denotes weights, independent of the
tested velocity. They can depend on the root and character multiplier. The estimate is for each fixed weight system separately. On a uniform contracted matrix the expected fraction
of corank-one completions whose null vector has weight below $c_1a$
is $\exp(-\Omega(a))$ for small $c_1$, by uniformity of the null line.
Markov twice allows this fraction to be $\exp(-\Omega(a))$
except on $\exp(-\Omega(a))$ of prefixes of a typical root.
Discard these completions. For a fixed projective normal $w$,
normalize by all $a$-sets in its pool. Each remaining summand
is an average of characters of the uniform row $wY$ on a vector
supported on at least $c_1a$ of the chosen slots, with fixed bounded
weights. Indeed eliminating the prefix identifies the right vector
with its restriction to the remaining columns up to a nonzero factor.
In an even moment $b\sim c_2 n/a$ each supported slot must occur
again in another draw by orthogonality. At least $c_1ba/2$ slots
repeat earlier labels. Exposing each set without replacement gives
\[
             2^{ba}(Cba/n)^{c_1ba/2}\le\exp(-\Omega(n))
\]
for small fixed $c_2$. Markov at any constant multiple of $\eta$
costs $\exp(o(n))$. A local bias above a fixed multiple of $\eta$
requires $\Omega(\eta p^a)$ exceptional normals since all pool
weights are $O(p^{-a})$ and sum to $O(1)$. They contain $a-o(a)$
independent rows, with independent projected velocities.
Enumeration costs $p^{O(a^2)}$, giving local tail
$\exp(-\Omega(na))$. Applying \eqref{amplify} for velocities proves
the claim. This includes affine phases and arbitrary fixed weights
from a second root.

\paragraph{Velocity encoding at the new scale.}
We need the large-spectrum count
\[
 \#\{v:|b(v)|\ge\delta_*\}
 \le p^{O((n^{1+\alpha}+rn^{1-\alpha})\log n)}
 =\exp(o(D n^{-\beta})).
\]
Here are details of the two changes to the local comparison.
First, in each pool the bottom columns in hyperplane coordinates
are independent uniform before typicality, conditional on pool
indices. Except with probability $\exp(-\Omega(a))$ over the block,
simultaneously in all pools, any function of the column indices of
modulus at most one correlates above $\xi=n^{-\theta}$ with at most
$O(\xi^{-2})$ distinct bottom characters. To see this, take the
class of real parts of complex linear combinations of characters
with coefficient $\ell^1$ norm at most one, on a pool of size
$M=\Theta(n)$. The expected supremum of the empirical mean minus
the population mean for absolute values of these functions is
$O(\sqrt{a/M})$. Indeed introduce an independent sample and swap
each pair using independent signs, bounding the expectation by
twice the expected supremum of the signed empirical mean of
absolute values. Removing absolute values inside that signed sum
can only increase the expectation: at each sign the sum of the
two suprema is the supremum over two functions of their remaining
sums plus the difference of their absolute values at that coordinate,
bounded by using the absolute difference and interchanging the two
functions. The resulting supremum is the maximum modulus of a
signed character average, of expectation $O(\sqrt{a/M})$ by Hoeffding.
The same holds for imaginary parts. Bounded differences gives
deviation $\xi/10$ with failure $\exp(-\Omega(n\xi^2))$, enough for
all pools. For $m$ correlating characters rotate their phases to
align and average. Its population $L^2$ norm is $m^{-1/2}$, whereas
its empirical mean modulus exceeds $\xi$. The preceding bound
gives $\xi\le 2/\sqrt m+\xi/2$. Require this property outside
$\exp(-\Omega(a))$ of prefixes by Markov.

Second, for the bottom or augmented block of height $b=a-1,a$,
write $M_v=p\Pr(vH_{\rm block}=0)$ on the pool. Except for
polynomially many rows all nonzero rescaled biases are at most
$\xi$, by fixing the appended coefficient and applying the preceding
estimate. Work with replacement and take $j=b-\lceil C\log n\rceil$.
For the rank $R_j$ after $j$ draws,
\[
 \E p^{j-R_j}=p^{-b}\sum_v M_v^j=1+O(a^2/n)+O(n^{-10}).
\]
Indeed the exceptional rows, including zero, contribute $O(n^{-10})$ for large
$C$. On the others expand about one to second order, using $a\xi=o(1)$.
The sum of linear terms over all rows vanishes since columns are
nonzero. Removing the exceptional rows from that linear sum costs only $p^{-b}\operatorname{poly}(n)$ after normalization. The mean square of $M_v-1$ is $O(1/n)$ by pairwise
independence of distinct column tests. Thus the probability of early rank loss is
$o(\delta_*)$, since $2\alpha+e<1$. For the remaining $O(\log n)$
steps use the one-block rank comparison. The ordinary rows contribute
$O(\log n/\sqrt n)$ by Parseval on distinct columns and
$M_v^i=O(1)$. The polynomially many exceptional nonzero rows contribute
$o(\delta_*)$ provided $M_v\le p(1-\lambda)$, taking
$\lambda=C'\ln n/a$ with large $C'$. The uniform process also has
negligible early failure. Returning to sampling without replacement changes the bound by $O(a^2/n)$.

Thus the same velocity predictor proof applies with list density
$\gamma\gtrsim\delta_*$ and record length
$O(a^2+N\log n+a/\gamma+a\lambda N)=O(n\log n)$.
The local-to-global bound gives the claimed count. Note that
$\alpha>\beta$ and $\alpha+2\beta<1$.

\paragraph{Completing the transfer and lift.}
Use $\eta$ instead of $\tau$ in the coset and mixed arguments.
The weighted estimate holds for any fixed positive multiple of $\eta$,
so it absorbs the constant normalization in passing from $T$ to $J$.
The stronger weighted moment gives a constant exceptional count
per coset, and $p^{2k}\eta$ is superpolynomially small.
Use $\delta_*$ for the unique large linear bias and a sufficiently
small fixed threshold for the affine bias. The intermediate cosets
contribute $\exp(-\Omega(D))$ after choosing the fixed threshold small,
and those with a large linear bias contribute
$\exp(o(D n^{-\beta})-\Omega(D n^{-\beta}))$. In the mixed estimate
the exceptional count saves $\exp(-\Omega(D))$ while survival costs
only $\exp(o(D))$ beyond the uniform probability.

The free label counts for one or two matrices are now asymptotic to
$r/p^l,s/p^l$ respectively in probability, with fixed relative
deviations exponentially unlikely in $r$. A uniform pair of free
sets of size $u$ has distance at least $c_3r$ except with probability
$2^{-\Omega(r)}$ by the hypergeometric tail, since $v\gtrsim u$.
On the good fibre a constant fraction are common bases by the same
variance argument, so the ball bound holds with this scale as well.
Use $\Delta_1=c_3r$ and take even moment and rank cutoff of order
$A\log n$ with sufficiently large constant $A$ in the fourth-order
test. The isolated-basis gain $\Omega(r\sqrt n)$ dominates
$O(n\log^2 n)$ in the enumeration. The forest enumeration costs
$\exp(O(b\log b))$ for moment $b$. Low ranks cost $p^{O(k^3\log n)}
=2^{o(r)}$, and high ranks gain $2^{-\Omega(Ar\log n)}$ before
Markov, sufficient for $p^{t+O(k^3)}$ upon choosing $A$ first.
All conditional biases may therefore be taken $2^{-\Omega(r)}$,
with the rare linear-output threshold changed accordingly.
The marked-line bounds use $n^{8k}p^{-t/k}$ and
$Zp^{-t+O(\log^4 n)}$ as before. Finally
$t(k+\sqrt{2\log Z})=O((r\log n)^{3/2})=o(r^2)$, so the joint
inversion errors $2^{-\Omega(r^2)}$ remain negligible after summing
over all tests.
This proves the extension.
\end{proof}